\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Schemes of rational sequences and their differentials}}

\numberwithin{equation}{section}

\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{example}[equation]{Example}
\newtheorem{exercise}[equation]{Exercise}
\newtheorem{remark}[equation]{Remark}

\theoremstyle{plain}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{corollary}[equation]{Corollary}

\newcommand{\dQ}{\mathrm d_{\Q}}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathbf P}
\newcommand{\Om}{\Omega^1}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\N}{\mathbf N}
\newcommand{\U}{\mathcal U}
\newcommand{\mm}{\mathfrak m}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\den}{den}
\newcommand{\Dif}{\mathcal D}
\newcommand{\Ofin}{\OO_{\mathrm{fin}}}
\newcommand{\Oinf}{\OO_\infty}
\newcommand{\minf}{\mm_\infty}
\newcommand{\Dfin}{\Dif_{\mathrm{fin}}}
\newcommand{\Dinf}{\Dif_\infty}
\newcommand{\DfinQ}{\Dif_{\mathrm{fin},\Q}}
\newcommand{\DinfQ}{\Dif_{\infty,\Q}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbf R}
\newcommand{\dl}{\mathrm d\log}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\rad}{rad}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cI}{\mathcal{I}}

\newcommand{\Qstar}{\,{}^*\Q}
\newcommand{\Rstar}{\,{}^*\R}
\newcommand{\Lstar}{\,{}^*L}
\newcommand{\Zstar}{\,{}^*\Z}
\newcommand{\Mstar}{\,{}^*M}

\begin{document}
\title{Schemes of rational sequences and their differentials}
\date{December 21, 2026}

\begin{abstract}
This note is the product of asking GPT-6.3 to extract some geometry from OpenAI's  proofs \cite{OAIrepo} of several major number-theoretic conjectures, including the \emph{abc} conjecture.  We construct a collection of fields $k$, and schemes $X_{/k}$ with many curvelike properties, together with a point $\infty$ in each $X$, such that:
\begin{enumerate}
   \item
The pullback along the inclusion $\Spec\kappa(\infty)\to X$ induces an injection
   \[
  H^0(X,\Om_{X/k})\hookrightarrow\Om_{\kappa(\infty)/k}.
\] 
This is an apparently deep consequence of \cite[Corollary~9.2]{OAI}.
\item The injectivity in (1) implies the \emph{abc} conjecture.
 \end{enumerate} 
\end{abstract}
\maketitle

\section*{Methodology} A first draft of this note was entirely generated by GPT-6.3 following a request that the model read the repository \cite{OAIrepo} and identify geometric structures underlying the work. The first draft was then thoroughly rewritten by the contributor.

\section{The field of rational sequences}

Let $(x_n)$ be a sequence of rational numbers. For each $n\ge 1$ write the rational number $x_n$ uniquely as
\[
 x_n=\frac{a_n}{b_n},\qquad a_n,b_n\in\Z,\quad b_n>0,\quad
 \gcd(a_n,b_n)=1 .
\]
In particular $0$ is written $0/1$. The \emph{denominator}
$\den(x_n)$ is $b_n$. The \emph{logarithmic height} of $x_n$ is
\[
               h(x_n)=\log\max\{|a_n|,b_n\},
\]
where $\log$ is the natural logarithm. Write $\log^+u=\log\max(1,u)$.

\subsection*{Large sets} We fix once and for all a nonprincipal ultrafilter $\U$ on $\N=\{1,2,\ldots\}$,
and call its elements \emph{large}.
Recall that this means:
\begin{enumerate}
\item Every set with finite complement is large, and no finite set is large.
\item The intersection of two large sets is large, and every set
containing a large set is large.
\item For each $S\subseteq\N$, exactly one of $S$ and $\N\setminus S$
is large.
\end{enumerate}

If $L$ is any nonempty set, write $\Lstar$ for the set of all sequences $(x_n)$ of elements of $L$,
taken up to the equivalence relation that identifies $(x_n)$ and $(y_n)$ if and only if $\{n:x_n=y_n\}$ is large. If $L$ is a field then we claim that $\Lstar$ is a field under componentwise addition and multiplication of sequences.
Indeed, if $x = (x_n) \ne 0$ then $\{n:x_n\ne 0\}$ is large. Define a sequence $x^{-1}$ whose $n$th component is $x_n^{-1}$ if $x_n \neq 0$, and $0$ otherwise. Then  $x^{-1}$ is an inverse of $x$. 

Evidently $\Qstar \hookrightarrow \Rstar$. Functions $f : \Q \to \R$ extend naturally to functions $\Qstar \to \Rstar$ by setting $f(x) = ( f(x_n) )$ for any representative $(x_n)$ of $x$. Thus we can for example extend the logarithmic height function $h$ and the denominator function $\den$ to functions on $\Qstar$.

\subsection*{Growth conditions}
A \emph{height scale} is a sequence $H = (H_n)$ of positive real numbers such that
$H_n\to \infty$. 

For an element $x \in \Rstar$, write
\begin{align*}
 x =O(H)
 &\quad\Longleftrightarrow\quad
 \text{for some $C>0$, the set $\{n:|x_n| \le C H_n\}$ is large},\\
 x =o(H)
 &\quad\Longleftrightarrow\quad
 \text{for every $\epsilon>0$, the set $\{n:|x_n|\le\epsilon H_n\}$ is large}.
\end{align*}
Note that $x = O(H)$ is equivalent to the
existence of a representative $(x_n)$ for $x$ such that $x_n = O(H_n)$ in the usual sense. We caution that the same need not be true for $o(H)$, because the large set in the definition may depend on $\epsilon$. However it is true that if $x_n = o(H_n)$ in the usual sense, then $x = o(H)$.

\section{The two rings}\label{sec:rings}

Fix a height scale $H$.

\begin{definition}\label{def:rings}
Inside $\,{}^*\Q$ form the fields
\[
\boxed{ \quad K=\{x: h(x) =O(H)\},\qquad k=\{x:h(x)=o(H)\}. \quad }
\]
The smaller field $k$ will be our field of constants.  
Inside $K$ form the rings
\[
 \boxed{\quad
 \Ofin=\{x \in K:\log \den(x) =o(H)\},\qquad
 \Oinf=\{x \in K:\log^+ |x| =o(H)\}.
 \quad }
\]
 The fields $K$ and $k$ are defined in \cite[\S2.3]{OAI}, and rings whose intersections with $K$ are precisely $\Ofin,\Oinf$ appear in the work of Yasumoto~\cite[\S4]{Yas83}. The field $K$ is the ultraproduct of the fields $\Q$ with
heights $h/H_n$ in the sense of \cite[Construction~11.9]{GVF}.
\end{definition}

\begin{remark}\label{rem:algebra}
  The claim that $K,k$ are fields follows from the relations $h(xy)\le h(x)+h(y)$,
$h(x+y)\le h(x)+h(y)+\log2$, and $h(1/x)=h(x)$ for $x\ne0$. The proof that $\Ofin$ and $\Oinf$ are rings is similar. If $a/b$ is written in lowest terms then the inequalities $h(a),h(b) \le h(a/b)$ imply that if $a/b \in k$ then $a,b \in k$. Thus $k$ is the fraction field of $k \cap \Zstar$. Similarly $K$ is the fraction field of $K \cap \Zstar$.
\end{remark}

\begin{remark}\label{rem:intersection} The relation
  \[
        h(x)=\log \den(x) +\log^+|x| 
\]
proves that $\Ofin \cap \Oinf = k$.  On the other hand every $x\in K$ can be written as the sum of an element of $\Ofin$ and an element of $\Oinf$,
by taking the integer part and fractional part at each index. We also note that $K$ is the fraction field of $\Ofin$:\ indeed, if we write $x = a/b$ in lowest terms then one sees that both $a,b \in \Ofin$.

We are going to construct a geometric space from the diagram $\Ofin \subset K \supset \Oinf$, with $\Ofin$ playing the role of the affine part, $\Oinf$ the local ring at infinity, and $k$ the base field. The relation $\Ofin \cap \Oinf = k$ will mean that the elements regular on both parts are exactly the constants.
\end{remark}

For $H_n=n$  these conditions have the following concrete meanings. Suppose $ x = (x_n) \in \Qstar$, with $x_n = a_n/b_n$ as before. Then $x \in K$ iff $|a_n|$ and $b_n$ are bounded by $e^{Cn}$ 
for some fixed $C$ and on some large set. Now suppose $x \in K$. Then
\begin{itemize}
\item $x \in k$ iff $|a_n|$ and $b_n$ are bounded by $e^{\epsilon n}$
for each $\epsilon > 0$, on a large set depending on $\epsilon$.
\item $x \in \Ofin$ iff $b_n$ is bounded by $e^{\epsilon n}$
for each $\epsilon > 0$, on some large set depending on $\epsilon$.
\item $x \in \Oinf$ iff $|x_n|$ is bounded by $e^{\epsilon n}$
for each $\epsilon > 0$, on some large set depending on $\epsilon$.
\end{itemize}

\begin{example}\label{ex:membership}
Take $H_n=n$. Each of the following sequences belongs to $K$.
\[
\begin{array}{c|ccc}
 x_n & \Ofin & \Oinf & k\\ \hline
 n^2+1                 & \text{yes}&\text{yes}&\text{yes}\\
 2^n                   & \text{yes}&\text{no} &\text{no}\\
 2^{-n}                & \text{no} &\text{yes}&\text{no}\\
 2^n/(2^n+1)           & \text{no} &\text{yes}&\text{no}\\
 3^n/2^n               & \text{no} &\text{no} &\text{no}
\end{array}
\]
\end{example}

For each $x\in K^\times$, either $x$ or $1/x$ belongs to $\Oinf$,
since one of $|x_n|\le1$ and $|x_n|>1$ holds on a large set.
This is precisely what it means for $\Oinf$ to be a valuation ring with fraction field $K$. Its maximal
ideal is
\[
 \minf=\{x\in K:\text{for some $c>0$, $|x_n|\le e^{-cH_n}$
 on a large set}\}.
\]
Indeed, for $x\ne0$ the displayed condition is exactly the failure of
$1/x$ to belong to $\Oinf$.
For example, if $H_n=n$ then the sequence $(2^{-n})$ lies in $\minf$, while the sequence $(1/n)$ does not.

\begin{definition}\label{def:degree-at-infty}
  For $x\in K^\times$ define its \emph{degree at infinity} by the formula
\[
                  \delta(x)=\lim_{\U}\frac{\log|x_n|}{H_n}.
\]
The ultrafilter limit exists automatically because the quotient $\frac{\log|x_n|}{H_n}$ is bounded on a large set, and is unique because $\R$ is Hausdorff. Extend the function $\delta(x)$ to all of $K$ by setting $\delta(0) = -\infty$. 

The degree at infinity satisfies $\delta(xy)=
\delta(x)+\delta(y)$ for nonzero $x,y$, and
$\delta(x+y)\le\max(\delta(x),\delta(y))$ since $\log 2=o(H_n)$. The image of $\delta$ on $K^\times$ is all of $\R$, by rounding $\exp(cH_n)$ for $c>0$ and
taking reciprocals. 
\end{definition}

Now it is easy to see that 
\[
 \Oinf=\{\delta\le0\},\qquad \minf=\{\delta<0\}
\]
while $\delta(a) \ge 0$ for all nonzero $a \in \Ofin$.  

\begin{proposition}\label{prop:bezout}
  The ring $\Ofin$ is a B\'ezout ring whose units are exactly $k^{\times}$.
\end{proposition}

\begin{proof}
For the second statement, if
$x=a/b\in K^\times$ is written in lowest terms with $b>0$, then
\[
  h(x)=\max\{\log\den(x),\log\den(1/x)\}.
\]
Thus $x$ and $1/x$ both belong to $\Ofin$ if and only if
$x\in k^\times$.

To see that every finitely generated ideal of $\Ofin$ is
principal, it suffices by induction to consider an ideal generated
by two nonzero elements $a,b$. Since the denominator of each element
of $\Ofin$ belongs to $k^\times$, we may suppose without loss of generality that $a=(a_n)$ and $b=(b_n)$ are sequences of positive
integers, necessarily of height $O(H)$.

Put $g_n=\gcd(a_n,b_n)$ and $g=(g_n)$. Evidently $g$, $a/g$,
and $b/g$ belong to $\Ofin$, since they are represented by
sequences of integers of height $O(H)$. For each $n$ choose
integers $u_n,v_n$ such that
\[
  u_na_n+v_nb_n=g_n,\qquad
  |u_n|\le b_n,\quad |v_n|\le a_n.
\]
These bounds ensure that
$u=(u_n)$ and $v=(v_n)$ belong to $\Ofin$. Thus $ua+vb=g$,
and consequently $a\Ofin+b\Ofin=g\Ofin.$
\end{proof}

\begin{exercise}\label{exercise:log-field}
Put $\rho=(e^{-H_n})$. The valuation $-\delta$ is the restriction to $K$ of the valuation on Robinson's field of asymptotic numbers \cite[\S4]{Rob}. Show that the induced map on residue fields identifies $\Oinf/\minf$ with the logarithmic field of Todorov and Wolf~\cite[\S3]{TW}.
\end{exercise}

\section{Differentials}\label{sec:differentials}

Form the $K$-vector space $\Omega^1_{K/k}$  of K\"ahler differentials, with one formal symbol
$\dd x$ for every $x\in K$, subject to the relations
\[
 \dd(x+y)=\dd x+\dd y,\qquad
 \dd(xy)=x\,\dd y+y\,\dd x,\qquad
 \dd c=0\quad(c\in k).
\]
Recall that there is an identification $\mathrm{Hom}_K(\Omega^1_{K/k},A) \cong \mathrm{Der}_k(K,A)$ for any $K$-vector space $A$.

\begin{proposition}\label{prop:pure-transc} Fix a height scale $H$.
\begin{enumerate}
  \item If $x \in K\setminus k$ then $x$ is transcendental over $k$.

  \item For $x \in K$ we have $\dd x = 0$ if and only if $x \in k$.
\end{enumerate}
  \end{proposition}

\begin{proof}  For (1) we recall an argument of Yasumoto~\cite[Lemma~1]{Yas83}, also given in \cite[\S2.3, p.~12]{OAI}. Suppose $x = p/q \in K^{\times}$ were algebraic over $k$, with $p$, $q$ in lowest terms. Clearing denominators in the minimal polynomial of $x$ gives
\[ a_d x^d + \cdots + a_0 = 0 \]
for some $a_i \in k \cap \Zstar$ with $a_0 a_d \neq 0$. The rational root theorem, applied componentwise, gives $q \mid a_d$ and $p \mid a_0$ in $\Zstar$. Thus $p,q\in k \cap \Zstar$ as well, and $x = p/q \in k$.
For (2), recall that in characteristic zero an element \(x\in K\) satisfies \(\dd x=0\) in \(\Omega^1_{K/k}\) if and only if it is algebraic over \(k\).
\end{proof}

For example, with $H_n=n$, we have seen that $t=(2^n)$ does not lie in $k$;\ therefore $\dd t \ne 0$.

\begin{definition}\label{def:dif}
A differential is \emph{regular on the finite part} if it can be
written as a finite sum $\sum_i a_i\,\dd b_i$ with $a_i,b_i\in \Ofin$.
It is \emph{regular at infinity} if it has such an expression with
$a_i,b_i\in \Oinf$. We denote these two sets by
\[
 \Dfin=\sum_{b\in \Ofin}\Ofin\,\dd b,\qquad
 \Dinf=\sum_{b\in \Oinf}\Oinf\,\dd b
 \qquad\text{inside }\Omega^1_{K/k}.
\]
A differential \emph{vanishes at infinity} if it lies in $\minf \Dinf$. 
\end{definition}

For $x \in K^\times$ we write $\dl x$ for $\tfrac{\dd x}{x}$. The following lemma is essentially due to Temkin \cite[Corollary~5.3.3]{Temkin}, but we give a direct proof.

\begin{lemma}\label{lem:d-infty}
For every $x \in K^\times$ and every $a \in \minf$ we have $a \cdot \dl x \in \minf \Dinf$.
\end{lemma}

\begin{proof}
We may suppose $a \neq 0$. Choose $u \in K^\times$ with $\delta(a) < \delta(u) < 0$. Choose $r \in \Z$ so that $\delta(u^{-r} x) \in (\delta(u),0]$. Setting $v = u^{-r} x$ we have $u,v \in \Oinf$ and $a/u, a/v\in \minf$. Consequently
\[ a \cdot \dl x = a \cdot \dl (u^r v) = r \frac{a}{u} \dd u + \frac{a}{v} \dd v \in \minf \Dinf \]
as claimed.
\end{proof}

The following remarkable fact is a consequence of the deep results of \cite[\S9.1, Cor.~9.2]{OAI}.
We will explain this deduction in Section~\ref{sec:source}.

\begin{theorem}[Vanishing theorem]\label{thm:vanish-concrete}
Fix a height scale $H$. Any differential that is regular on the finite part
and vanishes at $\infty$ is zero. In other words, 
\begin{equation*}\label{eq:V}
                        \Dfin\cap\minf \Dinf=0 . \tag{V}
\end{equation*}
\end{theorem}

\section{The vanishing theorem implies the \texorpdfstring{$abc$}{abc} conjecture}

We use \eqref{eq:V} to deduce the $abc$ conjecture of Masser and Oesterl\'e \cite[\S I.3, Conjecture~3]{Oes}. The three-point case of \cite[Theorem~2.3]{OAI} already gives this conclusion, as observed in \cite[Remark~2.4]{OAI}. The proof follows the logarithmic derivative argument for the Mason--Stothers theorem~\cite{Stothers,Mason} given in \cite[\S1, pp.~38--39]{Lang}.

\begin{theorem}\label{thm:abc}
Assume \eqref{eq:V} for every height scale. For each $\epsilon>0$ there is $C_\epsilon$ such that coprime
positive integers $a+b=c$ satisfy
\[
                c\le C_\epsilon\,\rad(abc)^{1+\epsilon},
\]
where $\rad(d)$ is the product of the distinct primes dividing $d$.
\end{theorem}

\begin{proof}
Suppose the ratio $c/\rad(abc)^{1+\epsilon}$ is unbounded.
Choose a sequence of equalities $a_n + b_n = c_n$ along which this ratio
tends to infinity.

Fix the height scale $H_n=\log c_n$. For the rest of the proof write $a = (a_n)$, $b = (b_n)$, and $c = (c_n)$. From the choice of height scale we have $a,b,c \in \Ofin$. Setting $P=\rad(abc)$, we have $P \in \Ofin$ as well, since it is bounded by $c^3$. Evidently $\delta(c) = 1$. The hypothesis that $c/P^{1+\epsilon}$ tends to infinity implies that $\delta(P) \le \tfrac{1}{1+\epsilon} < 1$. Thus $\delta(P/c) < 0$ and $P/c \in \minf$.

Write $x=a/c$, so that $1-x = b/c$.  We have
$h(x)=H$, so $x\notin k$ and $\dd x\ne0$. Consider the differential
\[
       \omega=\frac1c\,\dl\frac ab
              =\frac1c\,\frac{\dd x}{x(1-x)}.
\]
It suffices to find a nonzero $D\in\Ofin$ with $\delta(D)<1$
such that $D\omega$ is regular on the finite part. Indeed by Lemma~\ref{lem:d-infty} the differential $D\omega$ vanishes at infinity, and then by Theorem~\ref{thm:vanish-concrete} we find $D\omega = 0$, contradicting $\omega \neq 0$.

Choose a positive integer $m$ with $\delta(P)+3/m<1$ and put
\[
  D_n=\prod_{p\mid a_nb_nc_n}p^{\lceil v_p(a_nb_nc_n)/m\rceil}
      \le P_n(a_nb_nc_n)^{1/m}\le P_nc_n^{3/m}.
\]
Thus $D=(D_n)\in\Ofin$ and $\delta(D)<1$. For $y\in\{a,b,c\}$
write $y=s_1\cdots s_m$ by distributing each prime exponent
as evenly as possible among the $m$ factors at each index.
Each $s_i$ then divides $D$ in $\Ofin$, so
\[
  D\,\dl y=\sum_{i=1}^m\frac{D}{s_i}\,\dd s_i\in\Dfin.
\]
Since $b\omega=\dl(a/c)$ and $a\omega=-\dl(b/c)$, both $bD\omega$ and $aD\omega$ belong to $\Dfin$. Taking B\'ezout coefficients for $a_n,b_n$ bounded in absolute value by $c_n$
gives $a\Ofin+b\Ofin=\Ofin$, hence $D\omega\in\Dfin$ as desired.
\end{proof}

The construction in the final paragraph of the proof may be compared with \cite[Lemma~3.5 and Corollary~3.6]{V00}.

\section{Curves from rational sequences}\label{sec:the_curve}

Continue to fix a height scale $H$.

\begin{definition}\label{def:scheme}
Choose $t\in \Ofin$ with $\delta(t)>0$ and put $A_t=\Ofin[1/t]\cap \Oinf$.
Dividing any element of $\Ofin[1/t]$
by a high enough power of $t$ gives an element of $\Oinf$, hence of $A_t$.
It follows that $\Ofin[1/t]=A_t[1/(1/t)]$. Define $X$ to be the scheme obtained by
gluing
\[
            X_0=\Spec \Ofin,\qquad X_1=\Spec A_t
\]
along the open subset $D_0(t)$ in the first chart and the open subset $D_1(1/t)$ in the second.
Here we write $D_0(r)$ for the distinguished
open in $X_0$ corresponding to $r \in \Ofin$, and similarly for~$D_1$ in $X_1$.
\end{definition}

\begin{proposition}\label{prop:chart}
The scheme $X$ is integral and separated over $k$, with function
field $K$ and global sections $k$. The complement of $X_0$ is one point $\infty$ with local
ring $\Oinf$. The construction is independent of $t$.
\end{proposition}
\begin{proof}
Both charts have function field $K$. The map $\Ofin\otimes_k A_t\to
\Ofin[1/t]$ is onto since its image contains $1/t$, and this gives separatedness.

The complement of $X_0$ in $X$ is the closed subset of
$X_1=\Spec A_t$ cut out by $1/t$. We have
\[
                 \sqrt{(1/t)A_t}=\minf\cap A_t
\]
since if $x \in A_t$ and $\delta(x) < 0$ then any sufficiently large power of $x$ is divisible by $1/t$ in $A_t$. Write $\mathfrak p=\minf\cap A_t$. To prove that the complement of $X_0$ in $X$ is a single point with local ring $\Oinf$, it suffices to prove that $\mathfrak p$ is a maximal ideal such that the inclusion $(A_t)_{\mathfrak p} \subset \Oinf$  (which exists because every element of $A_t\setminus\mathfrak p$ is a unit
of $\Oinf$) is an equality.

Let $v\in\Oinf$. Both claims will follow if we can construct $g \in A_t$ with $g \equiv 1 \pmod{\minf}$ and $gv \in A_t$. For the local ring claim this is because $v = (gv)/g \in (A_t)_{\mathfrak p}$, while for the maximality of $\mathfrak p$ observe that the map $A_t/\mathfrak p \hookrightarrow \Oinf/\minf$ is surjective because the residue of $gv$ maps to the residue of $v$, and therefore $A_t/\mathfrak p$ is a field.

Choose $0\ne d\in\Ofin$ with $dv\in\Ofin$, which is possible
since $K$ is the fraction field of $\Ofin$. Choose $m$ large
enough that $m \cdot \delta(t)>\delta(d)$, so that $d/t^m\in\minf$.
By Remark~\ref{rem:intersection} we may write
\[
  \frac{t^m}{d}=b+w,\qquad b\in\Ofin,\quad w\in\Oinf
\]
or equivalently $1 = g + h$ with $g = bd/t^m$ and $h =wd/{t^m}$.
Since $h\in\minf$, we have $g \equiv 1 \pmod{\minf}$, so $g$ is a unit of $\Oinf$.
On the other hand $g\in\Ofin[1/t]$, so that
$g\in A_t\setminus\mathfrak p$. Finally,
\[
  gv=\frac{b(dv)}{t^m}\in\Ofin[1/t],
\]
and $gv\in\Oinf$ since both $g$ and $v$ belong to $\Oinf$.
Thus $gv\in A_t$ as desired.

The sets $D_0(r)\cup\{\infty\}$ for $0\ne r\in\Ofin$ form a
neighborhood basis at infinity. Indeed, applying the preceding
construction with $v=1$ and $d=r$, we obtain an element
$g=br/t^m\in A_t$ whose residue at $\infty$ is equal to $1$.
Thus the open $D_1(g)$ of $X_1$ contains $\infty$, and since
$r$ divides $g$ in $\Ofin[1/t]$ we have
\[
  D_1(g)\cap X_0\subseteq D_0(r).
\]
Consequently $D_0(r)\cup\{\infty\}=D_0(r)\cup D_1(g)$ is open in $X$.
Conversely, every open neighborhood of $\infty$ meets $X_0$
in a nonempty open set, since $X_0$ is dense in $X$, and
therefore contains some $D_0(r)\cup\{\infty\}$ with $r\ne0$.
This describes the topology
independently of $t$. The local rings inside~$K$ then determine the
sheaf, since a rational function is regular on an open precisely
when it belongs to all its local rings. In particular $H^0(X,\OO_X)=\Ofin\cap \Oinf=k$. 
\end{proof}

We now interpret Definition~\ref{def:dif} geometrically.
Let $\eta$ be the generic point of $X$, and write
$j:\Spec K\hookrightarrow X$ for its inclusion.
Consider the natural map
\[
  \Om_{X/k}\longrightarrow j_*\Om_{K/k}
\]
and let $\Dif$ be its image. Since $j$ is affine, the sheaf $j_*\Om_{K/k}$ is
quasi-coherent. By exactness of the global sections functor on quasi-coherent
sheaves over an affine scheme, for any nonempty affine open $U=\Spec A$ of $X$ we have
\[
  \Dif(U)=\operatorname{im}\bigl(
  \Om_{A/k}\longrightarrow\Om_{K/k}\bigr).
\]
Equivalently, $\Dif$ is the quotient of $\Om_{X/k}$ by
its torsion subsheaf, since formation of K\"ahler
differentials commutes with localization.

In particular $\Dif(X_0)=\Dfin$, and since $\Omega^1_{\Oinf/k} = 
(\Omega^1_{X/k})_\infty$ the stalk of $\Dif$ at $\infty$ is
precisely what we have previously called $\Dif_\infty$.
Therefore 
\begin{equation}\label{eq:sections}
H^0(X,\Dif)=\Dfin\cap \Dinf .
\end{equation}

\begin{remark}\label{rem:torsion-free}
In fact the natural map $\Om_{X/k}\to\Dif$ is an
isomorphism. Indeed, every local ring of $X$ is a
valuation ring containing the perfect field $k$, so
its module of K\"ahler differentials over~$k$ is
torsion-free by \cite[Corollary~6.5.21]{GR}.
\end{remark}

Theorem~\ref{thm:vanish-concrete} now admits the following reformulation.

\begin{theorem}\label{thm:vanish-scheme}
A global regular differential
that vanishes at $\infty$ is zero.  More precisely,
 writing $\kappa(\infty)=\Oinf/\minf$ for
the residue field at $\infty$,  the pullback along the inclusion $\Spec\kappa(\infty)\to X$
induces an injection
\[
  \boxed{\displaystyle
  H^0(X,\Om_{X/k})\hookrightarrow\Om_{\kappa(\infty)/k}.}
\]
  \end{theorem}

\begin{proof}
By \eqref{eq:sections} the evaluation map at $\infty$ sends $\omega\in \Dfin\cap \Dinf$ to
its class in $\Dinf/\minf \Dinf$, and its kernel is $\Dfin\cap\minf \Dinf$. By Theorem~\ref{thm:vanish-concrete} this kernel is zero.
\begin{equation}\label{eq:V2}
  \boxed{\displaystyle
    \operatorname{ev}_\infty\colon H^0(X,\Dif)
    \hookrightarrow \Dinf/\minf\Dinf .}
\end{equation}
By Remark~\ref{rem:torsion-free} the source of
\eqref{eq:V2} is naturally identified with $H^0(X,\Om_{X/k})$.
To identify the target, observe that $\minf^2=\minf$ because $\delta(K^\times) = \R$.
Since $\Dinf=\Om_{\Oinf/k}$, again by
Remark~\ref{rem:torsion-free}, the conormal exact sequence\[
  \minf/\minf^2 \longrightarrow
  \Dinf/\minf\Dinf \longrightarrow
  \Om_{\kappa(\infty)/k} \longrightarrow 0
\]
gives a canonical isomorphism
\[
  \Dinf/\minf\Dinf \cong \Om_{\kappa(\infty)/k},
\]
as claimed.
\end{proof}

\begin{example}\label{ex:elliptic}
We show that $H^0(X,\Dif)\ne0$ for every height scale $H$, 
so that Theorem~\ref{thm:vanish-concrete} and Theorem~\ref{thm:vanish-scheme} have nontrivial content.

Let $E/\Q$ be any elliptic curve of positive rank, and
choose a point $P\in E(\Q)$ of infinite order. Fix a
projective embedding of $E$ associated to a symmetric
very ample line bundle, and write $h_E$ for the corresponding
logarithmic height. By the theory of the canonical height,
there is a constant $c>0$ such that
\[
  h_E([m]P)=cm^2+O(1).
\]
Taking $m_n=\lceil\sqrt{H_n}\rceil$ and $P_n=[m_n]P$,
we obtain a sequence of rational points satisfying
\[
  h_E(P_n)\sim cH_n.
\]
Consequently the sequence $(P_n)$ defines a point of
$E(K)\setminus E(k)$. 

Lemma~\ref{lem:extension} below shows that the point $(P_n)$ extends to a
morphism $f :X\to E_k$. As before, let $\eta$ be the generic point of $X$. If $f(\eta)$
were a closed point of $E_k$, its residue field would
be a finite extension of $k$ contained in $K$, hence
equal to $k$ by Proposition~\ref{prop:pure-transc}.
This contradicts $(P_n) \not\in E(k)$. Thus $f(\eta)$ is the generic
point of $E_k$, and $f$ is dominant. The resulting inclusion $k(E)\hookrightarrow K$ induces
a map
\[
  K \otimes_{k(E)} \Om_{k(E)/k}\to \Om_{K/k}
\] that is automatically injective since we are in characteristic $0$. 
(Alternatively, the injectivity can be seen by noting that the source is one-dimensional over $K$, and for any nonconstant $u\in k(E)$ we have $\dd u\ne0$
in the target by Proposition~\ref{prop:pure-transc}.)
Consequently pullback induces an injection
\[
  H^0(E_k,\Om_{E_k/k})\hookrightarrow H^0(X,\Dif)
\]
and because the source is
one-dimensional, the claim follows.
\end{example}

\begin{lemma}\label{lem:extension}
Let $Y$ be a proper variety over $k$. Every $K$-point of $Y$
extends uniquely to a morphism $X\to Y$.
\end{lemma}

\begin{proof}
Every local ring of $X$ is a valuation ring. Indeed, this
holds at $\infty$ by construction, and elsewhere because
every localization of a B\'ezout domain at a prime ideal
is a valuation ring. Consequently, by the valuative criterion of properness,
a $K$-point of $Y$ extends to a morphism
$\Spec\OO_{X,s}\to Y$ for every $s\in X$. Since $Y$ is
of finite type over $k$, each such morphism extends to
a neighborhood of $s$. These morphisms agree on overlaps
by separatedness, since they agree at the generic point.
\end{proof}

\section{In what sense is \texorpdfstring{$X$}{X} a curve?}\label{subsec:why-a-curve}

We mention a few properties of $X$ that justify thinking of it as a curve.

\vskip 0.2cm
\emph{Cohomological dimension.}
We claim that $X$ has cohomological dimension one
for quasi-coherent sheaves. Indeed, $X_0$, $X_1$, and $X_0\cap X_1$
are all affine, so the cover $X=X_0\cup X_1$ computes the
cohomology of any quasi-coherent sheaf $\mathcal F$ on $X$.
Since the \v{C}ech complex has terms only in degrees zero and one,
\[
  H^i(X,\mathcal F)=0\qquad(i>1).
\]

For the structure sheaf, the \v{C}ech calculation gives
\[
  H^0(X,\OO_X)=\Ofin\cap A_t=k,\qquad
  H^1(X,\OO_X)=\frac{\Ofin[1/t]}{\Ofin+A_t}=0.
\]
The first calculation uses $\Ofin\cap\Oinf=k$, and the second
uses $\Ofin+\Oinf=K$ (Remark~\ref{rem:intersection}). Indeed,
given $x\in\Ofin[1/t]$, write $x=b+w$ with $b\in\Ofin$ and
$w\in\Oinf$. Then $w=x-b$ also belongs to $\Ofin[1/t]$, so
$w\in A_t$.

To see that $H^1$ can be nonzero (so that the cohomological dimension of $X$ is exactly $1$, rather than at most $1$) let $i:\Spec\kappa(\infty)\to X$ be the inclusion of the
closed point at infinity, with ideal sheaf $\mathcal I_\infty$.
The exact sequence
\[
  0\longrightarrow\mathcal I_\infty\longrightarrow\OO_X
  \longrightarrow i_*\kappa(\infty)\longrightarrow 0
\]
therefore identifies $H^1(X,\mathcal I_\infty)$ with the
cokernel of evaluation at $\infty$, i.e.,
\[
  H^1(X,\mathcal I_\infty)\cong\kappa(\infty)/k.
\]
This quotient is nonzero. For example, $2$ has no square root in
$k\subset\Qstar$, but we can construct one in $\kappa(\infty)$.
Take $N_n=\lceil e^{H_n}\rceil$ and
$q_n=\lfloor N_n\sqrt{2}\rfloor/N_n$. Then $q=(q_n)\in\Oinf$
since $q_n$ is bounded and $h(q_n)\le H_n+O(1)$.
The estimate $|q_n^2-2|\le 3e^{-H_n}$ gives $q^2-2\in\minf$,
so that $q^2 = 2$ in $\kappa(\infty)$.

\vskip 0.2cm
\emph{Rational functions of one variable.}
The choice of the element $t$ in Definition~\ref{def:scheme} gives a morphism
$\pi_t:X\to\PP^1_k$ defined by $t$ on $X_0$ and $1/t$ on $X_1$, and
sending $\infty$ to $\infty$. The
rational functions of $t$ recover the two standard affine
charts of $\PP^1_k$;\ more precisely, we claim that
\[
  \Ofin\cap k(t)=k[t],\qquad A_t\cap k(t)=k[1/t].
\]
To see this, observe that since $\delta(t)>0$, the leading term of any nonzero
polynomial $P(t)$ over $k$ has strictly larger degree at infinity
than all the other terms. Thus $t$ is transcendental over $k$ and
\[
  \delta\left(\frac{P(t)}{Q(t)}\right)
    =(\deg P-\deg Q)\delta(t)
\]
for nonzero $P,Q\in k[T]$. In particular $\Oinf\cap k(t)$ is
the usual local ring of $\PP^1_k$ at infinity.

Now suppose $P(t)/Q(t)\in\Ofin$. Polynomial division writes
this function as a polynomial in $t$ plus a remainder $R(t)/Q(t)$ with $\deg R < \deg Q$. This remainder belongs to $\Ofin\cap\minf=0$,
proving that $\Ofin\cap k(t)=k[t]$. Inverting $t$ gives
$\Ofin[1/t]\cap k(t)=k[t,1/t]$. Among the elements of $k[t,1/t]$
the ones in $\Oinf$ are precisely the polynomials in
$1/t$, proving that $A_t \cap k(t) = k[1/t]$.

\vskip 0.2cm
\emph{Degrees of line bundles.}
As we will see in \S\ref{sec:degree}, line bundles on $X$,
like those on $\PP^1_k$, are classified up to isomorphism by
their degree. On $X$ the degree takes values in $\R$, and
$\pi_t^*\OO_{\PP^1_k}(1)$ has degree~$\delta(t)$.

\section{Line bundles on \texorpdfstring{$X$}{X}}\label{sec:degree}

\subsection{Line bundles and divisors}
Let $\LL$ be a line bundle on $X$. Since an invertible fractional ideal 
of a B\'ezout domain is principal, the $\Ofin$-module $\LL(X_0)$ is free of rank one, while
$\LL_\infty$ is free since $\Oinf$ is local. Regarding $\LL(X_0)$ and $\LL_\infty$ as subsets of the ambient $\LL_\eta \cong K$, we may write 
\[
                \LL(X_0)=\Ofin e,\qquad \LL_\infty=\Oinf\lambda e
\]
for some $\lambda \in K^{\times}$.

Conversely any
such pair gives a line bundle, necessarily unique since a subsheaf of the constant sheaf with value $Ke$ is determined by its stalks. To see this, write $\lambda=a/b$ with $a,b\in \Ofin$
nonzero. Set $U = D_0(ab) \cup \{\infty\}$, which we have previously seen is a neighborhood of $\infty$ in $X$. Set $\LL|_{X_0}=\cO_{X_0}e$ and $\LL|_U=\cO_U\lambda e$. These agree on the overlap $X_0 \cap U = D_0(ab)$ because $\lambda$ is a unit there, and so they glue to give a line bundle $\LL$ on $X$.

Since $\Ofin^\times=k^\times\subseteq\Oinf^\times$,
the line bundle $\LL$ is trivial if and only if
$\lambda\in\Oinf^\times=\ker(\delta)$. Taking tensor
products of line bundles corresponds to taking products of the transition functions, and so
we obtain an isomorphism $\Pic(X) \cong K^{\times}/\Oinf^{\times}$ given by taking a line bundle $\LL$ to the class of~$\lambda$. On the other hand the degree function $\delta$ is a surjective homomorphism $K^\times \to (\R,+)$ whose kernel is precisely $\Oinf^\times$. Consequently, we may define the \emph{degree} of a line bundle $\LL$ on $X$ to be $\deg\LL=\delta(\lambda)$, and we obtain:

\begin{proposition}\label{prop:degree-pic}
The degree map induces an isomorphism $
  \deg\colon\Pic(X)\xrightarrow{\sim}\R.$
\end{proposition}

Now let us analyze the effective Cartier divisors on $X$. Let $\LL$ be the line bundle of degree $d$ on $X$, and suppose $\delta(\lambda) = d$. For nonzero $a \in \Ofin$, the section $a \cdot e \in \LL(X_0)$ extends to a section of $\LL$ if and only if $a \cdot e \in \Oinf \lambda e$, if and only if $\delta(a) \le \delta(\lambda)$. Thus $H^0(X, \LL) = \{ a e  : a \in \Ofin,\ \delta(a) \le \deg \LL \}$, and 
the effective Cartier divisors are therefore parameterized by pairs $(\LL,a)$ with nonzero $a \in \Ofin$ satisfying $\delta(a) \le \deg(\LL)$, taken up to multiplication by $H^0(X, \mathcal{O}_X)^{\times} = k^\times$. 

The ideal sheaf $\cI_D \subset \cO_X$ corresponding to the pair $(\LL,a)$ is the image of the multiplication-by-$ae$ map $\LL^{-1} \to \cO_X$, which cuts out the closed subscheme $\{a = 0\}$ of $X_0$ and $\{ a/\lambda = 0 \}$ on a neighborhood of $\infty$. 
In particular the effective Cartier divisors $D$ supported away
from $\infty$ are the ones corresponding to pairs $(\LL,a)$ with $\delta(a) = \delta(\lambda) = \deg \LL$. They are
 parameterized by
$(\Ofin\setminus\{0\})/k^\times$, and we write $\delta(D)$ for $\deg \LL$ (equivalently $\delta(a)$) in this case.

\begin{lemma}\label{lem:red}
Every effective Cartier divisor $D$ supported away from
$\infty$ contains a largest reduced effective Cartier
divisor, denoted $\red(D)$.

Explicitly, suppose $D$ corresponds to $a\in\Ofin$. Multiplying $a$ by a unit if necessary,
we may assume $a = (a_n)$ for a sequence of positive
integers $a_n$. Then $\red(D)$ corresponds to $\rad(a) = (\rad(a_n))$, and we have
\begin{equation}\label{eq:red}
      \delta(\red(D))=\lim_\U\frac{\sum_{p\mid a_n}\log p}{H_n}.
\end{equation}
\end{lemma}

\begin{proof}
The effective Cartier divisor  supported away from $\infty$ corresponding to $b\in\Ofin$
is contained in $D$ if and only if $b\mid a$, and is
reduced if and only if $b\Ofin$ is a radical ideal.

For any nonzero $x,y\in\Ofin$, we may suppose after
multiplication by units that $x_n,y_n$ are positive
integers. Recall that $x\mid y$ in $\Ofin$ if and only if
$\log\den(y/x)=o(H)$. Suppose that each $x_n$ is squarefree. Then
\[
  \den(y_n/x_n)
  =\prod_{\substack{p\mid x_n, p\nmid y_n}}p.
\]
Observe that this denominator depends on $y$ only through the set
of prime factors of each~$y_n$, and not the exponents. Thus for any positive integer
$j$ we have an equivalence
\[
  x\mid y^j \iff x\mid y \iff x\mid\rad(y)
\]
of divisibilities in $\Ofin$, where $\rad(y)=(\rad(y_n))$.
The first equivalence shows that $x\Ofin$ is radical. In particular $\rad(a)$ divides $a$ and generates a radical
ideal.

Conversely, suppose $b\Ofin$ is radical with $b = (b_n)$ 
represented by a sequence of positive integers, and write
$b_n=c_n^2d_n$ with $d_n$ squarefree. 
Since $(cd)^2=bd$ we have $b\mid(cd)^2$,
and hence $b\mid cd$ by radicality. But $cd/b=1/c$,
so $c$ is a unit. Thus each nonzero radical principal ideal
admits a generator of the form $b = (b_n)$ with each $b_n$ squarefree.

Finally if $b\mid a$
and $b\Ofin$ is radical, we may suppose by the previous
paragraph that each $b_n$ is squarefree. The equivalence
 $b\mid a \iff b\mid\rad(a)$ then gives $b\mid\rad(a)$, as desired.
\end{proof}

\begin{corollary}
If $a = (a_n) \in \Ofin$ for positive integers $a_n$, then $a \Ofin$ is a radical ideal if and only if
$\delta(a) = \delta(\rad(a))$.
\end{corollary}

\begin{proof}
Since $\rad(a)\mid a$ and $\rad(a)\Ofin$ is radical,
Lemma~\ref{lem:red} shows that $a\Ofin$ is radical if
and only if $a/\rad(a)$ is a unit of $\Ofin$.
This is equivalent to $\delta(a/\rad(a))=0$.
\end{proof}

 We emphasize that $\red(D)$ need not coincide with the underlying reduced subscheme of $D$. For instance with
$H_n=n$ and $a_n=2^n$ the ideal $a\Ofin$ is proper, so the corresponding divisor $D$ is nonempty.
On the other hand $\rad(a) = (2)$ is a unit and $\red(D)$ is empty. In particular the underlying reduced subscheme of $D$ cannot be a Cartier divisor in this example.

\begin{remark}
  The degree in \eqref{eq:red} is the ultralimit of Vojta's truncated counting function for $[0]$ at $a_n$, divided by $H_n$, with the infinite place omitted \cite[\S\S1--2]{V98}.
\end{remark}

\subsection{The degree inequality}  For any nonzero $a\in\Ofin$ write $D_a$ for the
corresponding effective Cartier divisor supported away
from infinity. We extend the notation $\rad(a)$ to
arbitrary nonzero $a\in\Ofin$ by writing $a = x/y$ 
in lowest terms and setting $\rad(a) = \rad(|x|)$.
Since the denominator $y$ is a unit, Lemma~\ref{lem:red} gives $\red(D_a)=D_{\rad(a)}.$
In particular $\rad(a)$ is well-defined up to a unit
if $a$ is specified up to a unit.

For a reduced effective Cartier divisor $D$ supported away from
$\infty$ we put
\[
 \Dfin[D]=\Dfin+\sum_{\substack{0\ne b\in \Ofin\\\red(D_b)\subseteq D}}\Ofin\,\dl b,
\] 
and similarly set $\Dinf[\infty]=\Dinf+\sum_{x\in K^\times}\Oinf\,\dl x.$  Note that
Lemma~\ref{lem:d-infty} implies $\mm_\infty \Dinf[\infty] = \mm_\infty \Dinf$.

Let $\mathcal F$ be the quasi-coherent sheaf on $X_0$
associated to $\Dfin[D]$. Define a subsheaf $\Dif[D,\infty]$
of the constant sheaf $\Om_{K/k}$ by setting
\[
\Dif[D,\infty](U)=
\begin{cases}
\mathcal F(U) & \infty\notin U,\\
\mathcal F(U\cap X_0)\cap\Dinf[\infty] & \infty\in U
\end{cases}
\]
for every nonempty open $U\subseteq X$.

We claim that the stalk of $\Dif[D,\infty]$ at $\infty$
is precisely $\Dinf[\infty]$. One inclusion is immediate
from the definition. Conversely, suppose $\omega\in\Dinf[\infty]$.
Since $K$ is the fraction field of $\Ofin$, the quotient
rule gives $\Dfin\otimes_{\Ofin}K=\Om_{K/k}$, and there exists
$0\ne r\in\Ofin$ such that $r\omega\in\Dfin$. Thus
$\omega\in\mathcal F(D_0(r))$. Since $D_0(r)\cup\{\infty\}$
is an open neighborhood of $\infty$, we obtain
\[
  \omega\in\Dif[D,\infty](D_0(r)\cup\{\infty\}),
\]
as desired.

\begin{definition}\label{def:logline}
A \emph{line of logarithmic differentials with allowed finite poles
$D$} is a line bundle~$\LL$ on $X$ together with a generically nonzero map
$\LL\to\Dif[D,\infty]$. If $\LL$ has transition function $\lambda$, giving 
a generically nonzero map $\LL\to\Dif[D,\infty]$
amounts to choosing a nonzero $\omega\in\Om_{K/k}$ with
\[
         \omega\in \Dfin[D],\qquad \lambda\omega\in \Dinf[\infty].
\]
Since $\LL$ is locally free of rank one and $X$ is integral,
a generically nonzero map as in this definition
is injective.
\end{definition}

\begin{theorem}\label{thm:equiv}
Fix a height scale $H$. The vanishing statement \eqref{eq:V} 
is equivalent to the following: for all line bundles $\LL$ on $X$ and
reduced effective Cartier divisors $D$ supported away from infinity,
we have
\begin{equation*}\label{eq:D}
       \boxed{\displaystyle
         \LL\hookrightarrow\Dif[D,\infty]
             \quad\Longrightarrow\quad\deg\LL\le\delta(D).}\tag{D}
\end{equation*}
\end{theorem}

\begin{proof}
Assume \eqref{eq:D}. If the vanishing statement \eqref{eq:V} fails, choose a nonzero
$\omega\in \Dfin\cap\minf \Dinf$. Write
$\omega=\sum u_i\,\dd v_i$ with $u_i\in\minf$, $v_i\in \Oinf$.
Choose a nonzero $u_i$ such that $\delta(u_i)$ is maximal and call it $u$.
Then all $u_i/u$ belong to $\Oinf$. Thus $\Ofin\omega$ and
$\Oinf u^{-1}\omega$ define a line bundle $\LL$ with a map $\LL \hookrightarrow \Dif[\varnothing,\infty]$. Since $\deg \LL = -\delta(u) > 0$, this contradicts \eqref{eq:D} with $D=D_1 = \varnothing$.

Conversely assume \eqref{eq:V}. Fix $D$ as in the statement and
write $D = D_a$ with $a = \rad(a)$, so that  $\delta(D)=\delta(a)$ and $\red(D_b)\subseteq D$ if and only if
$\rad(b)\mid a$ in $\Ofin$. For every $\eps>0$ we claim
\begin{align}
 &\omega\in \Dfin[D]\ \Longrightarrow\
    xa \omega\in \Dfin\ \text{for some nonzero } x\in \Ofin,\quad
                         \delta(x)<\eps,\label{eq:finite}
\end{align}
To check this, it suffices to consider $\omega$ of the form $\dl b$ with $\rad(b) \mid a$. (For a sum of $r$ such terms, apply the assertion to each term individually with $\eps/r$ in place of $\eps$, and take the product of the resulting multipliers $x$.) Multiplying $b$ by an element of $\Ofin^\times = k^\times$ leaves $\dl b$ unchanged, and so we may take
$b = (b_n)$ such that the $b_n$ are positive integers.  For a fixed positive integer $m$, write
\begin{equation*}
         b=x^m s_1\cdots s_{m-1}
\end{equation*}
in which, if $p^u \parallel b_n$ and $u = qm + r$ with $0 \le r < m$, then $p^q \parallel x_n$,
$p \parallel s_{1,n},\ldots,s_{r,n}$, and $p \nmid s_{r+1,n},\ldots,s_{m-1,n}$. 
 Now $s_i \mid a$ in $\Ofin$ for each $i$ and so, multiplying the identity
\[
       x \,\dl b=m \,\dd x+\sum_{i=1}^{m-1}(x/s_i)\,\dd s_i .
\]
by $a$, it suffices to observe that for $m$ sufficiently large we have $\delta(x) \le \delta(b)/m < \varepsilon$.


Now suppose $\LL\hookrightarrow\Dif[D,\infty]$ and take
$\lambda$ and $\omega$ as in Definition~\ref{def:logline}.
If $\deg\LL>\delta(D)$, choose
$0<\eps<\delta(\lambda)-\delta(a)$.
By \eqref{eq:finite} there exists a nonzero $x\in\Ofin$
with $\delta(x)<\eps$ such that $xa\omega\in\Dfin$.
But $\delta(xa/\lambda)<0$, so
\[
  0\ne xa\omega
  =\frac{xa}{\lambda}(\lambda\omega)
  \in\minf\Dinf[\infty]=\minf\Dinf,
\]
and therefore $xa\omega \in \Dfin \cap \minf\Dinf$, contrary to \eqref{eq:V}.
\end{proof}

For a Nevanlinna-theoretic analogue of the inequality of Theorem~\ref{thm:equiv},
see \cite[Corollary~5.2]{V00} with $d=1$. As Vojta explains
in \cite[p.~383]{Vcorr}, that result also follows from work
of P.-M.~Wong. An arithmetic estimate for a line mapping to
the logarithmic cotangent bundle of a fixed variety appears
in \cite[Corollary~9.2]{OAI}.

\section{Deduction of the vanishing statement from the OpenAI manuscript}\label{sec:source}

\subsection{Model-theoretic considerations}\label{sec:range}
In the paper \cite{OAI},  OpenAI
``works with a fixed recursive theory $T$,'' meaning that they specify a collection \(T\) of set-theoretic axioms and establish a height inequality in certain models of these axioms.
Here \emph{recursive} means that membership in its set of axioms is decidable, so that
the formal proofs in \(T\) can be effectively enumerated.  To deduce
\eqref{eq:V} we first need to know that in one such model the
field of rational numbers is exactly our field $\Qstar$.

The axioms of $T$ are those of ordinary set theory with choice
(ZFC), with one restriction and one addition. The Axiom of Replacement states
that if $f$ is a definable function and $S$ is a subset of its domain, then $f(S)$ is a set.
In the theory $T$ this axiom is imposed only
for functions $f$ given by formulas of bounded logical complexity
($\Sigma_{1000}$). The extra axiom is an arithmetic assertion concerning
integer matrices, congruences and polynomial identities,
with explicit bounds. Importantly, this assertion
is itself proved in ordinary mathematics in
\cite[\S\S3--5, Theorem~3.1 and Lemma~5.4]{OAI}.
Its inclusion among the axioms of $T$ ensures that it
holds in every model of $T$, including nonstandard ones.

A \emph{model} of $T$ is a universe of sets in which these axioms
hold. Each model has its own integers, rationals and reals.
Granting the arithmetic assertion, the reflection argument of
\cite[page~10]{OAI} gives a set $M$ which, equipped with the usual membership
relation, is a model of $T$, and whose integers,
rationals and reals are the ordinary ones. The restriction on the Axiom of Replacement makes the reflection argument go through.

Now perform on $M$ the same construction we performed on $\Q$.
Take sequences of elements of $M$ modulo agreement on a large set,
declaring that $(x_n)\in(y_n)$ if $x_n\in y_n$ on a large set.
In this ultrapower construction, the criterion of agreement on a large set is valid for any fixed
first-order assertion, i.e., any assertion built from equality and membership
by logical operations and by quantification over elements of the
model. This is a theorem of \L{}o\'s. For instance, if a solution
to an equation exists on a large set of indices, choosing one solution at
each such index gives a solution in the ultrapower. Thus the ultrapower $\Mstar$ still
satisfies the theory $T$, and its field of rationals is precisely $\Qstar$.

The height inequality \cite[Cor.~9.2]{OAI} requires that the model of $T$ satisfy one further property, namely
\emph{countable saturation}, which is \emph{not} satisfied in ordinary arithmetic. Countable
saturation means that a countable
list of first-order conditions on an unknown, with parameters
from the model, has a simultaneous solution whenever every finite
sublist does. For example, the conditions $x>1,x>2,\ldots$ on an
integer have no common solution in $M$, so that $M$ is not countably saturated.

In fact the ultrapower \emph{is} countably saturated. To see this,
suppose we are given a countable list of conditions
$\varphi_1(x),\varphi_2(x),\ldots$ in the ultrapower,
every finite sublist of which is simultaneously satisfiable.
Choose representative sequences of elements of $M$ for all the parameters
appearing in these conditions. By the theorem of \L{}o\'s,
for each fixed $j$ the conditions  $\varphi_1,\ldots,\varphi_j$ can be satisfied
simultaneously in $M$ on a large set of indices.

At index $n$ choose $x_n$ satisfying $\varphi_1,\ldots,\varphi_j$
for $0 \le j \le n$ as large as possible. For each fixed $j$,
the set of indices $n \ge j$ at which the first $j$
conditions can be satisfied is large, and by construction
$x_n$ satisfies all of them at every such index.
Thus $x=(x_n)$ satisfies the entire list in the ultrapower,
again by the theorem of \L{}o\'s.

From now on we will fix a countably saturated model of $T$.
For the application to \eqref{eq:V} one can take the ultrapower $\Mstar$. Call the numbers of the model \emph{internal}, and ordinary numbers \emph{standard}.
In $\Mstar$ the internal rationals are represented by
sequences of rationals and the standard ones by constant sequences.

The analogue of a height scale in this setting is an
internal real $H$ that exceeds every
standard integer (``unlimited'' in the terminology of \cite{OAI}). 
In the ultrapower $\Mstar$, every height scale in our
earlier sense gives such an $H$. For an internal real $r$ such that $|r| \le N$
for some standard integer $N$, its \emph{standard part} is the
ordinary real $\operatorname{st}(r)=\sup\{q\in\Q:q<r\}$. In the
ultrapower $\operatorname{st}((r_n))$ is just $\lim_\U r_n$.

We can now repeat the constructions of \S\ref{sec:rings}
in any countably saturated model of $T$. In
Definition~\ref{def:rings} take $x$ to range over the
internal rationals, and interpret $O(H)$ and $o(H)$ using
standard positive rational constants, as in \cite[\S2.3]{OAI}.
Thus $u = O(H)$ means that $\operatorname{st}(u/H)$ exists,
$u=o(H)$ means that 
$\operatorname{st}(u/H)=0$, and
$\delta(x)=\operatorname{st}(\log|x|/H)$ for $x\in K^\times$.
We do arithmetic inside the model (componentwise in the ultrapower)
but note that $K,k,\Ofin,\Oinf,X$ are constructed externally, since their definitions
quantify over standard integers. For instance
a sum of differentials has an ordinary finite number of terms.

\subsection{The height inequality}\label{sec:input}
We can now recall the statement of \cite[Cor.~9.2]{OAI}. 

\begin{theorem}\label{thm:oai}
Fix a countably saturated model of $T$ and a height scale $H$.
Let $Z/\Q$ be a smooth projective geometrically integral
variety of positive dimension and $B$ a reduced strict normal
crossings divisor with geometric components $B_j$. Let $z \in Z(K)$ be generic over
$\Q$ in the sense that it lies on no standard proper closed subvariety
of $Z$ defined over $\Q$.

Let $\LL$ be a line bundle on $Z$ and $h_{\LL}$ a logarithmic Weil height for $\LL$.
Fix a nonzero map $\LL\to\Om_{Z/\Q}(\log B)$ over $\Q$. For each geometric component $B_j$ of $B$ consider the composition
\[
\LL \otimes_{\Q} \overline{\Q} \to\Om_{Z/\Q}(\log B) \otimes_{\Q} \overline{\Q}
\xrightarrow{\operatorname{Res}_{B_j}}\cO_{B_j}.
\]
Let $J$ be the set of indices $j$ such that this composition
is generically nonzero. Then we have
\[
  \boxed{\displaystyle
    \operatorname{st}\left(\frac{h_{\LL}(z)}{H}\right)
    \le \sum_{j\in J}
    \operatorname{st}\left(\frac{N^{(1)}(B_j,z)}{H}\right).}
\]
Here $N^{(1)}(B_j,z)$ is the truncated counting function
which counts \emph{without multiplicity} the finite places $w$
at which $z$ reduces into $B_j$, each with weight
$\log\#\kappa(w)/[F:\Q]$, 
for a fixed number field $F$ of definition of $B_j$
\cite[\S\S1.1 and 9.1]{OAI}. 
\end{theorem}

In fact we will use only the case $B=\varnothing$, so that the map 
$\LL\to\Om_{Z/\Q}(\log B)$ has target $\Om_{Z/\Q}$, and the set $J$ is empty. In the setting of the ultrapower model $\Mstar$, the internal rational point~$z$ is represented by a sequence $(z_n)$ of points of $Z(\Q)$, and genericity means that
for each fixed proper closed subvariety over $\Q$ the $z_n$ avoid it
on a large set, which may depend on the subvariety. For instance
$(2^n)$ is generic on $\PP^1$ since any proper closed subset is
finite. In this setting the bound of Theorem~\ref{thm:oai} becomes simply
\begin{equation}\label{eq:oai}
  \boxed{\displaystyle
   \operatorname{st}\left(\frac{h_{\LL}(z)}H\right)
   =\lim_\U\frac{h_{\LL}(z_n)}{H_n}\le0.}
\end{equation}

\begin{remark}\label{rem:emb-height-point}
  It is straightforward to see that an internal rational point of $Z$ belongs to
$Z(K)$ if and only if its logarithmic projective height
in any fixed projective embedding is $O(H)$.
\end{remark}

\subsection{Heights and degrees}
We now identify the left side of \eqref{eq:oai} with a degree
on $X$. For the analogous comparison for one-variable function
fields see \cite[Theorem~4.4]{RR} and \cite[Lemma~6]{Yas83}.
For heights in ultraproducts see
\cite[Definition~2.4.3 and Lemma~2.4.4]{Hultberg}.

\begin{lemma}\label{lem:heightdegree}
Let $Z/\Q$ be projective. Each $z \in Z(K)$ extends uniquely to
$g:X\to Z$, and for every line bundle $\LL$ on $Z$ we have
\begin{equation}\label{eq:heightdegree}
            \deg g^*\LL =\operatorname{st}\left(\frac{h_{\LL}(z)}H\right).
\end{equation}
\end{lemma}
\begin{proof}
Since $Z_k$ is proper over $k$, Lemma~\ref{lem:extension} 
shows that each
$z\in Z_k(K)$ extends uniquely to a $k$-morphism $X\to Z_k$, or equivalently
to a $\Q$-morphism $X\to Z$.

Suppose first that $\LL$ is very ample, and choose an embedding
$Z\hookrightarrow\PP^N$ associated to $\LL$. Write
$z=[z_0:\cdots:z_N]$ in relatively prime internal integer
coordinates. Each $z_i$ belongs to $\Ofin$, since the projective
height of $z$ is $O(H)$ (\emph{cf}.~Remark~\ref{rem:emb-height-point}).

Let $s_0,\ldots,s_N$ be the global sections of $g^*\LL$
obtained by pulling back the coordinate sections of
$\OO_{\PP^N}(1)$. These sections generate $g^*\LL$ everywhere.
Moreover, since the map $g$ by construction sends the generic point $\eta$ of $X$
to $z$, we can choose a basis $e$ of the one-dimensional
$K$-vector space $(g^*\LL)_\eta$ such that
                  $ s_i=z_i e $
for all $i$.

We now compute the degree of $g^*\LL$ as in
\S\ref{sec:degree}. On the one hand,
\[
  (g^*\LL)(X_0)=\sum_{i=0}^N\Ofin z_i e=\Ofin e,
\]
where the second equality follows from the relative primality
of the $z_i$ by the same argument as in the proof of
Proposition~\ref{prop:bezout}. On the other hand, choose $j$ such that
$|z_j|=\max_i|z_i|$. Then $|z_i/z_j|\le1$ for every $i$,
so that $z_i/z_j\in\Oinf$. Consequently
\[
  (g^*\LL)_\infty=\sum_{i=0}^N\Oinf z_i e=\Oinf z_j e.
\]
By definition of degree we therefore have
\[
  \deg g^*\LL=\delta(z_j)
  =\operatorname{st}\left(\frac{\log\max_i|z_i|}{H}\right)
  =\operatorname{st}\left(\frac{h_\LL(z)}{H}\right),
\]
where we take $h_\LL$ to be the projective height associated
to our embedding $Z\hookrightarrow\PP^N$.

In general write $\LL = \LL_1\otimes \LL_2^{-1}$ with both $\LL_i$ very
ample, and subtract. The height $h_\LL$ is the difference of the
two projective heights, up to a difference of size $O(1)$, which disappears after dividing
by $H$ and taking standard parts.
\end{proof}

Combining Theorem~\ref{thm:oai} in the case $B=\varnothing$ with \eqref{eq:heightdegree}, we obtain the following.

\begin{theorem}\label{thm:oai-simple}
Fix a countably saturated model of $T$ and a height scale $H$.
Let $Z/\Q$ be a smooth projective geometrically integral
variety of positive dimension. Let $z \in Z(K)$ be generic over~$\Q$ in the sense that it lies on no standard proper closed subvariety
of $Z$ defined over $\Q$, and write $g : X \to Z$ for the unique extension of $z$ to a map from $X$.  Let $\LL$ be a line bundle on~$Z$ admitting a nonzero map $\LL\to\Om_{Z/\Q}$. Then 
\[
  \boxed{ \deg g^* \LL \le 0. }
\]
\end{theorem}

\subsection{Proof of vanishing}
Form the K\"ahler differentials $\Om_{K/\Q}$, so that there is a 
natural right-exact sequence 
\begin{equation}\label{eq:right-kahler} K \otimes_k \Om_{k/\Q} \to \Om_{K/\Q} \to \Om_{K/k} \to 0, 
\end{equation}
and write $\dQ$ for the universal derivation $\dQ:K\to\Om_{K/\Q}$. By analogy with Definition~\ref{def:dif} we set \[ \DfinQ = \sum_{b \in \Ofin} \Ofin \dQ b, \qquad \DinfQ = \sum_{b \in \Oinf} \Oinf \dQ b\] inside $\Om_{K/\Q}$.

\begin{lemma}\label{lem:change-constants}
Suppose that $\Dfin \cap \minf \Dinf \neq 0$. Then the natural map \[\DfinQ \cap \minf \DinfQ \to \Dfin \cap \minf \Dinf\] is nonzero.
\end{lemma} 

\begin{proof}
Choose nonzero $\omega \in \Dfin \cap \minf \Dinf$ and write 
\[
  \omega =\sum_i a_i\,\dd b_i = \sum_j u_j\,\dd v_j,\qquad
  a_i,b_i\in\Ofin,\quad u_j\in\minf,\quad v_j\in\Oinf.
\]
Form the elements
\[
  \alpha=\sum_i a_i\,\dQ b_i,\qquad
  \beta=\sum_j u_j\,\dQ v_j,
\]
so that $\alpha,\beta \in \Om_{K/\Q}$ both have image $\omega \in \Om_{K/k}$ but  themselves need not be equal. 

The right-exact sequence \eqref{eq:right-kahler} shows that we may write
\[
  \alpha-\beta=\sum_{\ell=1}^m w_\ell\,\dQ c_\ell,
  \qquad w_\ell\in K,\quad c_\ell\in k.
\]
If $\alpha=\beta$ we are done. Otherwise choose a standard rational $\rho>0$ with
$|u_j|\le e^{-\rho H}$ for all~$j$. We can multiply $\beta$ by
an integer as large as $e^{\rho H/2}$ and still have all its
coefficients in $\minf$. We use this freedom to approximate the
$w_\ell$ simultaneously. Put $B=\lfloor e^{\rho H/(2m)}\rfloor$.
Among the fractional parts of the first $B^m+1$ multiples of
$(w_\ell)$, two lie in the same box when we partition the unit
cube into $B^m$ equal cubes;\ this conclusion is possible because the pigeonhole principle is a theorem of ordinary finite arithmetic, and therefore holds inside the model, including for its nonstandard integers.  Subtracting gives internal integers $t$ and $n_\ell$ with  $1\le t\le B^m$
and $|tw_\ell-n_\ell|\le1/B$. Since $|n_\ell|\le t|w_\ell|+1$,
the integers $t$ and $n_\ell$ have height $O(H)$ and belong to $\Ofin$. Now
\[
 t\alpha-\sum_\ell n_\ell\,\dQ c_\ell
 =t\beta+\sum_\ell(tw_\ell-n_\ell)\,\dQ c_\ell .
\]
As $c_\ell\in k=\Ofin\cap\Oinf$, the left side belongs to
$\DfinQ$ and the right to $\minf\DinfQ$. Both sides have image $t \omega$ in $\Om_{K/k}$, which is nonzero.
\end{proof}

\begin{theorem}\label{thm:input}
The vanishing
statement \eqref{eq:V} of Theorem~\ref{thm:vanish-concrete} holds for every height scale. More generally
it holds for every height scale in every countably saturated
model of $T$.
\end{theorem}

The strategy of the proof is to construct a line bundle of the form
considered in Theorem~\ref{thm:oai-simple}, together with
a nonzero global section of its pullback to $X$ that vanishes
at $\infty$. By \S\ref{sec:degree} the latter forces the
pullback to have positive degree, while Theorem~\ref{thm:oai-simple} implies
that the degree of the pullback is non-positive, giving a contradiction.

\begin{proof}
Suppose for the sake of contradiction that  $\Dfin \cap \minf \Dinf \neq 0$. By Lemma~\ref{lem:change-constants} 
there exists
\[
  \omega = \sum_i a_i\,\dQ b_i = \sum_j u_j\,\dQ v_j, \qquad
  a_i,b_i\in\Ofin,\quad u_j\in\minf,\quad v_j\in\Oinf
\]
with nonzero image in $\Om_{K/k}$. Let $F/\Q$ be the field extension
inside $K$ generated by the elements $a_i, b_i, u_j, v_j$. The two
expressions for $\omega$ already agree inside $\Om_{F/\Q}$ since in characteristic $0$ this space
injects into $\Om_{K/\Q}$.

Enumerate the $a_i,b_i,u_j,v_j$ as $x_1,\ldots,x_N$.
We regard the tuple $(x_1,\ldots,x_N)$ as a $K$-point
of $\mathbf A^N_\Q$. Its Zariski closure over $\Q$
is the affine variety
\[
   \Spec\Q[x_1,\ldots,x_N]
\]
with function field $F$. Let $Z_0$ be its closure in
$(\PP^1_\Q)^N$, and let $Z\to Z_0$ be a projective
resolution of singularities over $\Q$. Thus $Z$ is smooth
and projective with function field $\Q(Z)=F$ as well. We may regard
$\omega$ as a nonzero rational differential form on $Z$, so in particular $\dim Z>0$.
By the same rational root theorem argument as in the proof
of Proposition~\ref{prop:pure-transc}(1), $\Q$ is algebraically
closed in $K$;\ consequently $Z$ is geometrically integral.
The inclusion $F\subset K$ gives a point $z \in Z(K)$ lying over
the generic point of $Z$. The advantage of compactifying
inside a product of projective lines is that each
$x_i\in\Q(Z)$ defines a morphism
$Z\to\PP^1$, obtained by composing $Z\to Z_0$ with the
corresponding projection. In particular this holds for
each $b_i$ and $v_j$, a fact we will use below.

We wish to extend $F\omega$ to a line subbundle of
$\Om_{Z/\Q}$, possibly after a birational modification
of~$Z$. Let $p:P\to Z$ be the projective bundle parametrizing
lines in the fibres of $\Om_{Z/\Q}$, equipped with its
tautological line subbundle
\[
  \OO_P(-1)\hookrightarrow p^*\Om_{Z/\Q}.
\]
The line $F\omega$ defines a rational section
$\sigma:Z\dashrightarrow P$ of $p$. Let $Z'$ be a
projective resolution of the closure of the image of
$\sigma$, and write $q:Z'\to P$ for the resulting morphism,
so that $\pi=p\circ q:Z'\to Z$ is birational.

Pulling back the tautological inclusion along $q$ gives
a line subbundle on $Z'$
\[
  \LL:=q^*\OO_P(-1)\hookrightarrow\pi^*\Om_{Z/\Q}
\]
with generic fibre $F\omega$. In particular $\LL$ is
locally a direct summand of $\pi^*\Om_{Z/\Q}$. Moreover,
the composite
\[
  \LL\hookrightarrow\pi^*\Om_{Z/\Q}\to\Om_{Z'/\Q}
\]
is nonzero, since the second arrow is generically an
isomorphism by birationality of $\pi$.

Since $\Q(Z')=F$, the inclusion $F\subset K$ also gives
a point $z'\in Z'(K)$ lying over the generic point of $Z'$
and satisfying $\pi(z')=z$. Thus $z'$ is generic over $\Q$. 
Let $g':X\to Z'$ be the
$\Q$-morphism extending $z'$, and put $g=\pi\circ g'$,
so that $g$ extends $z$. Applying Theorem~\ref{thm:oai-simple}
gives
\[
  \deg (g')^*\LL \le0.
\]

We will obtain a contradiction by constructing a nonzero
global section of $(g')^*\LL$ vanishing at~$\infty$.
Put $\mathcal E=g^*\Om_{Z/\Q}$. Then $(g')^*\LL$
is a line subbundle of $\mathcal E$, and its generic fibre
is the line spanned by
\[
  s=1\otimes\omega\in\mathcal E_\eta
  =K\otimes_F\Om_{F/\Q}.
\]
We first show that $s$ is a global section of $\mathcal E$
vanishing at $\infty$.

Indeed, since $b_i\in\Ofin$, the composite
$X_0\xrightarrow{g}Z\xrightarrow{b_i}\PP^1$ factors
through $\mathbf A^1$. To see this, the function $b_i$
on $X_0$ defines a morphism $X_0\to\mathbf A^1$
which agrees with the composite at the generic point,
hence everywhere by separatedness. Thus $b_i$ is regular
on an open subset of $Z$ containing $g(X_0)$, so that
$\dQ b_i$ pulls back to a section of $\mathcal E$ over
$X_0$. Since $a_i\in\Ofin$, the expression
$\omega=\sum_i a_i\,\dQ b_i$ gives $s\in\mathcal E(X_0)$.

Similarly, since $v_j\in\Oinf$, the same argument with
$\Spec\Oinf$ in place of $X_0$ shows that $\dQ v_j$
pulls back to an element of $\mathcal E_\infty$.
Since $u_j\in\minf$, the expression
$\omega=\sum_j u_j\,\dQ v_j$ gives
$s\in\minf\mathcal E_\infty$.

Since
locally we may project $\mathcal E$ onto the direct
summand $(g')^*\LL$, and the projection fixes $s$, we obtain 
$s\in ((g')^*\LL) (X_0)$ and $s \in \minf ((g')^*\LL)_{\infty}$.
In the notation
of \S\ref{sec:degree}, write
\[
 ((g')^*\LL)(X_0)=\Ofin e,\qquad
 ((g')^*\LL)_\infty=\Oinf\lambda e,\qquad s=ae.
\]
Then $0\ne a\in\Ofin$ and $a/\lambda\in\minf$, so
\[
  \deg (g')^*\LL=\delta(\lambda)>\delta(a)\ge0,
\]
a contradiction.
\end{proof}

\end{document}